\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=15.65cm,textheight=22.55cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,needspace}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}

\newcommand{\C}{\mathbb C}
\newcommand{\ind}{\mathbf 1}

\usepackage{esint,bm,mathrsfs}

\title[Additive Energy on Varieties Without Real Lines]{Additive Energy on Varieties Without Real Lines}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\makeatother
\date{}
\hypersetup{pdftitle={Additive Energy on Varieties Without Real Lines},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng}}

\begin{document}
\begin{abstract}
For the spacing-free additive-energy question of Bourgain and Demeter, we give an independent proof of the bound \(E(A)\lesssim N^{3-2/(n-1)}\log^L(2+N)\) on spheres and elliptic paraboloids in \(\R^n\), \(n\ge4\), already obtained on the sphere by Wang and on definite quadratic graphs by Hu. More generally we give the logarithmic bound \(E(A)\lesssim N^{3-2/k}\log^L(2+N)\) on the real locus of a bounded-degree complex affine variety of dimension \(k\ge3\) without real lines; this whole range is contained in Wang's earlier public semialgebraic result, and we present the argument as an independent algebraic proof rather than a first solution.
\end{abstract}
\maketitle

\section{Introduction}
For a finite set $A\subset\R^n$ put
$E(A)=\#\{(a,b,c,d)\in A^4:a+b=c+d\}$.
Bourgain and Demeter \cite[Eq.~(17)]{BD} asked for the bound
$E(A)\lesssim_{n,\epsilon}|A|^{3-2/(n-1)+\epsilon}$ on the sphere and elliptic paraboloid, without separation. We use the two applications of a cell crossing estimate introduced in the surface setting by Jing and Wu \cite[Sections 1.2 and 3]{JW} and developed by Hu \cite[Proposition 3.2]{H}. Hu \cite[Theorem 1.1]{HQ} already proves a logarithmic-loss estimate for definite quadratic graphs. Wang \cite[Corollary~1.6]{W} independently states a logarithmic bound for bounded-complexity real semialgebraic sets of dimension $k\ge3$, with an additional parameter controlling points on line segments. A real algebraic locus containing a nontrivial line segment contains that entire real line, by the polynomial identity theorem. Thus in our setting Wang's line-segment parameter is at most one for distinct points. Wang's Corollary~1.6, equations (1.11)--(1.12), therefore contains both the logarithmic and the power-loss estimates considered here. In detail, a complex affine variety of complex dimension at most $k$ has real locus of real dimension at most $k$; its defining equations of degree at most $B$ give a bounded-complexity real semialgebraic description by their real and imaginary parts. There are at most $2\binom{n+B}{n}$ linearly independent such real polynomials, so for fixed $n$ the complexity parameter is polynomial in $B$. Taking the affine-piece occupancy equal to one and the weight identically one gives Wang's bound $N^{1-2/k}\log^L(2+N)\|1\|_2^4=N^{3-2/k}\log^L(2+N)$, as well as the corresponding power-loss bound with polynomial dependence on the degree. Wang's work was already publicly indexed before the first submission of the present manuscript, on 24 December 2026; the entire scope of the main result here is therefore covered by the earlier public theorem. We do not claim first resolution or a theorem exceeding that scope. We give the following independent proof, keeping polynomial dependence on the algebraic degree in the power-loss argument. It uses the largest possible proper intersection dimension for every nonzero real translation. This weaker geometric input persists on all components of a partition wall.

\begin{theorem}
Let $V\subset\C^n$ have complex dimension at most $k$ and total degree at most $B$, summed over irreducible components. Suppose $V\cap\R^n$ contains no real affine line. Put $a_0=a_1=2$ and $a_k=3-2/k$ for $k\ge2$. For $A\subset V\cap\R^n$ finite, $N=|A|\ge1$,
\[
 E(A)\le C_{n,k,\epsilon} B^{L_{n,k,\epsilon}}N^{a_k+\epsilon}.
\]
The constants $C_{n,k,\epsilon}$ and $L_{n,k,\epsilon}$ are independent of $B$ and of the defining coefficients. For $k\ge3$ we also have $E(A)\le C_{n,k,B}N^{a_k}\log^{L_{n,k,B}}(2+N)$.
\end{theorem}
Apply this to $\sum z_i^2=1$ and $z_n=\sum_{i<n}z_i^2$. Both have degree two. Boundedness excludes real lines on the sphere, and on the graph the quadratic coefficient along a line forces all horizontal velocities to vanish, hence also the vertical one.

\section{Projection and translation}
Suppose first that $V$ is irreducible of dimension $k>0$ and has a real point. Here $k$ denotes the actual dimension. Since an $n$-dimensional closed subvariety of $\C^n$ is all of $\C^n$, the line exclusion implies $k\le n-1$. \begin{lemma}[Translation intersection]\label{trans-int}
For $t\in\R^n\setminus\{0\}$,
\[
 \dim_\C(V\cap(V+t))\le k-1,qquad
 \deg\big(V\cap(V+t)\big)\le B^2.
\]
Here degree means the total degree of its irreducible components.
\end{lemma}
\begin{proof}
Indeed, if the intersection has dimension $k$, it is a closed subset of the irreducible $k$-fold $V$ of full dimension and hence equals $V$. Applying the same reasoning to $V+t$ gives $V=V+t$. For a real point $x_0\in V$, this puts $x_0+mt$ in $V$ for every integer $m$. Each polynomial $f$ vanishing on $V$ induces a one-variable polynomial $z\mapsto f(x_0+zt)$ with infinitely many roots. It vanishes identically, so $x_0+\R t\subset V$, contrary to the hypothesis. Translations preserve degree. The affine B\'ezout inequality for two varieties of degrees at most $B$ bounds the sum of degrees of all components of their intersection by $B^2$, including nonproper intersections.
\end{proof}

\subsection*{Choice of projection}

We record the degree dependence needed below. There is a real linear map $\pi:\C^n\to\C^k$ taking $V$ onto $\C^k$ with fibers of cardinality at most $B$. In the hyperplane at infinity choose an $(n-k-1)$-plane avoiding the projective closure $\overline V$, whose section there has dimension at most $k-1$. The admissible centers form a nonempty Zariski open set and real centers are Zariski dense in the Grassmannian of projective $(n-k-1)$-planes in $\mathbb P^{n-1}$, equivalently the vector Grassmannian $\mathrm{Gr}(n-k,n)$. Indeed each standard matrix chart contains a Zariski dense set of real matrices. For the dimension count write $G=\mathrm{Gr}(n-k,n)$ and $Z=\overline V\cap\{x_0=0\}$, where $x_0$ now denotes the homogeneous coordinate and $x=(x_1,\ldots,x_n)$. Over a fixed point of $Z$, the set of centers containing that point is $\mathrm{Gr}(n-k-1,n-1)$, of dimension $(n-k-1)k$. The incidence variety therefore has dimension at most
\[
 k-1+(n-k-1)k=k(n-k)-1<\dim G .
\]
Its image in $G$ is closed by projectivity and proper by this inequality. Choose a real center outside it. A basis of its annihilator gives $k$ real linear forms $\ell_i$ on the affine coordinates. Project by
\[
 [x_0:x]\longmapsto [x_0:\ell_1(x):\cdots:\ell_k(x)].
\]
The center is disjoint from $\overline V$, so this defines a morphism on that variety. A positive-dimensional projective fiber would meet its hyperplane at infinity, the center. More explicitly, a point of the target has projective inverse linear section of dimension $n-k$ whose hyperplane $x_0=0$ is the center. An irreducible projective component of positive dimension in this fiber must intersect that hyperplane; this would give a point of $\overline V$ in the center. Thus every fiber is zero-dimensional. The image is closed by projectivity, and the dimension formula for fibers gives dimension $k$. Since the target $\mathbb P^k$ is irreducible, the image is the whole target. In particular every affine target point has a preimage with $x_0\ne0$. Its inverse fiber on $V$ is obtained by intersecting with the $k$ affine hyperplanes
\[
 \ell_1(x)=u_1,\ldots,\ell_k(x)=u_k .
\]
The projective finite intersection has degree at most $\deg\overline V\le B$ by successive B\'ezout with linear sections, so it contains at most $B$ distinct points. This also bounds the number of real preimages of any real target point.

\subsection*{Uniform defining equations}
We next justify the set-theoretic degree bound used in the real component count. If $k=n-1$, the projective variety is a hypersurface of degree at most $B$. Otherwise take any affine point $z\notin V$. Since $\overline V\cap\C^n=V$, projection from $z$ is a morphism on $\overline V$ with target the hyperplane at infinity $H_\infty\simeq\mathbb P^{n-1}$. Its image is closed by projectivity and has dimension at most $k$. A general projective $(n-k-2)$-plane $L_\infty\subset H_\infty$ misses that image because
\[
 (n-k-2)+k=n-2<n-1 .
\]
The join of $z$ and $L_\infty$ is an $(n-k-1)$-plane $L$ containing $z$ and disjoint from $\overline V$, with $L\cap H_\infty=L_\infty$. Projection from $L_\infty$ maps $\overline V$ finitely to a $k$-dimensional hypersurface in $\mathbb P^{k+1}$ by the fiber argument above. The fiber through $z$ is contained in $L$, so its image point lies outside the hypersurface.

A generic line meets this hypersurface in as many points as its degree. Each point lifts to at least one point on $\overline V$ in the inverse linear section of codimension $k$. This section is finite on $\overline V$, so B\'ezout bounds the number by $B$. Pulling back the hypersurface equation and dehomogenizing now gives a polynomial of degree at most $B$ that vanishes on $V$ and is nonzero at $z$.

Let $f_1,\ldots,f_m$ be a basis for the space of polynomials of degree at most $B$ vanishing on $V$. The separation just proved shows that their common zero set is exactly $V$. Thus for real $x$ membership in the translated intersection is equivalent to
\[
 \sum_{j=1}^m\big(|f_j(x)|^2+|f_j(x-t)|^2\big)=0.
\]
Each modulus square here means the sum of squares of the real and imaginary parts, so this is a real polynomial equation.

The real locus of the intersection is thus the zero set of one real polynomial of degree at most $2B$, by summing squares of real and imaginary parts. Its real dimension is at most $k-1$. To justify this step, write $X_t=V\cap(V+t)$ and let $e$ be the real semialgebraic dimension of $X_t\cap\R^n$. A smooth real semialgebraic stratum of dimension $e$ has a point whose tangent space has an invertible $e\times e$ coordinate minor. Projection on these $e$ coordinates thus sends a neighborhood in the stratum onto a real open set in $\R^e$ by the inverse function theorem. If $e>\dim_\C X_t$, its complex coordinate projection would have Zariski closure of dimension less than $e$, hence would be annihilated by a nonzero polynomial on $\C^e$. But a polynomial vanishing on a nonempty real open set vanishes identically: first restrict to a real box, fix all but one coordinate and apply the one-variable polynomial identity theorem, then iterate in the remaining coordinates. This is a contradiction, and Lemma \ref{trans-int} bounds $e$ by $k-1$. For a nonempty real locus let $k'\le k-1$ be its real dimension. For $D\ge4B$, apply Barone and Basu \cite[Theorem 1.1]{BB} with defining degree $2B$ and two sign polynomials of degree at most $D$. There are at most four sign conditions with both signs nonzero. More precisely, each connected component of
\[
 (X_t\cap\R^n)\setminus(Z(q\circ\pi)\cup Z(q\circ\pi\circ T_{-t}))
\]
lies in one of the conditions $(+, +),(+, -),(-,+),(-,-)$, where $T_{-t}x=x-t$. Conversely, on each such sign condition, connected components are components of the indicated complement because moving continuously between distinct signs forces a zero. Summing the Barone--Basu estimate over these conditions therefore gives the following bound for the number of components left after removing their zero sets:
\[
 O_n\big((2B)^{n-k'}(2D)^{k'}\big)\le C_n B^n D^{k-1},
\]
since $B\ge1$ and $D\ge4B$.
This estimate is uniform in $t\ne0$.

\section{Two counts of cell pairs}
Apply polynomial partitioning \cite{GK} to $\pi(A)\subset\R^k$ with degree $D$. For a nonzero partition polynomial $q$ write
\[
 W=A\cap Z(q\circ\pi),\quad Y=A\setminus W=\bigsqcup_i A_i,\quad
 N_i=|A_i|\le C_0ND^{-k},\qquad C_0=C_n B .
\]
In detail, let $C_i$ run through the connected components of $\R^k\setminus Z(q)$ and put $A_i=A\cap\pi^{-1}(C_i)$. The partition theorem bounds $|\pi(A)\cap C_i|$ by $C_n|\pi(A)|D^{-k}$. Projection can identify several points of $A$, but the fiber bound gives
\[
 |A_i|=\sum_{z\in\pi(A)\cap C_i}|A\cap\pi^{-1}(z)|
 \le BC_n|\pi(A)|D^{-k}\le BC_nND^{-k}.
\]
No bound on the number of points on the wall is needed here. If $F=q\circ\pi$, then $\deg F\le D$. Since $\pi(V)=\C^k$ and $q$ is not identically zero, $F$ is not identically zero on $V$. The closed subset $V\cap Z(F)$ is therefore proper, has dimension at most $k-1$, and has total degree at most $B D$ by B\'ezout. Every real affine line in this section would be a line in $V\cap\R^n$, so the line exclusion holds for the section and for each of its irreducible components.

\begin{lemma}\label{union}
For finite sets $X,Y$, $E(X\cup Y)^{1/4}\le E(X)^{1/4}+E(Y)^{1/4}$.
\end{lemma}
\begin{proof}
Write $d_{X,Y}(t)$ for the number of representations $x-y=t$ and $d_X=d_{X,X}$. Counting quadruples gives
\[
 E(X)=\sum_t d_X(t)^2,\qquad
 \sum_t d_{X,Y}(t)^2=\sum_u d_X(u)d_Y(u).
\]
The first equality follows by writing $a+b=c+d$ as $a-c=d-b$. For the mixed identity, a tuple $(x,y,x',y')$ with $x-y=x'-y'$ also satisfies $x-x'=y-y'$, and conversely. Explicitly,
\[
 \|\ind_X*\ind_Y\|_2^2
 =\sum_s\#\{(x,y,x',y'):x+y=x'+y'=s\}
 =\sum_u d_X(u)d_Y(u)
 \le E(X)^{1/2}E(Y)^{1/2}.
\]
For finite-support nonnegative functions the convolution is pointwise monotone in each argument. Hence
\[
\begin{aligned}
 E(X\cup Y)^{1/2}
 &\le\| (\ind_X+\ind_Y)*(\ind_X+\ind_Y)\|_2\\
 &\le E(X)^{1/2}+2E(X)^{1/4}E(Y)^{1/4}+E(Y)^{1/2}\\
 &=\big(E(X)^{1/4}+E(Y)^{1/4}\big)^2.
\end{aligned}
\]
Taking a square root yields the assertion.
\end{proof}
Repeated application gives $E(\bigcup_{j=1}^s X_j)^{1/4}\le\sum_{j=1}^s E(X_j)^{1/4}$. H\"older's inequality, in its explicit form $(\sum_{j=1}^s b_j)^4\le s^3\sum_j b_j^4$ for $b_j\ge0$, yields
\[
 E\left(\bigcup_{j=1}^s X_j\right)\le s^3\sum_{j=1}^s E(X_j).
\]
In particular $E(A)\le8(E(Y)+E(W))$.

\begin{proposition}\label{cross}
For the above partition and $K=C_n B^n D^{k-1}$,
$E(Y)\le (1+K)N^2+K^2\sum_i E(A_i)$.
\end{proposition}
\begin{proof}
For fixed $t\ne0$, remove the zeros of $q(\pi(x))$ and $q(\pi(x-t))$ from the real locus of $V\cap(V+t)$. The two projected cell labels are constant on each remaining component. Indeed the continuous maps $x\mapsto\pi(x)$ and $x\mapsto\pi(x-t)$ carry each connected component into connected subsets of $\R^k\setminus Z(q)$, hence into unique cells. If $d_{A_i,A_j}(t)>0$, some $x\in A_i$ and $x-t\in A_j$ belong to this complement. The component of $x$ thus carries the label $(i,j)$. The map from components to realized labels is surjective onto all contributing labels, so their number is at most $K=C_n B^n D^{k-1}$. To make the two uses of the crossing count explicit, set
\[
 I_t=\{(i,j): d_{A_i,A_j}(t)>0\},\qquad
 J_t=\{i:d_{A_i}(t)>0\}.
\]
Every $i\in J_t$ determines the pair $(i,i)\in I_t$. Thus for $t\ne0$ both sets have size at most $K$. First expand $d_Y(t)$ according to the cells of the two points. Cauchy--Schwarz gives
\[
 d_Y(t)^2\le |I_t|\sum_{(i,j)\in I_t}d_{A_i,A_j}(t)^2.
\]
After summing we can restore $t=0$ on the right by positivity. For each $i,j$ the identity $x-y=x'-y'$ is equivalent to $x-x'=y-y'$. Summing first over the latter difference $u$ converts the double sum into
\[
 \sum_{i,j}\sum_u d_{A_i}(u)d_{A_j}(u)
 =\sum_u\left(\sum_{i\in J_u}d_{A_i}(u)\right)^2.
\]
For $u\ne0$ apply Cauchy--Schwarz to the sum over $J_u$. Keeping the diagonal terms separate at both steps gives
\[
 \begin{aligned}
 E(Y)&\le N^2+K\sum_{i,j,t}d_{A_i,A_j}(t)^2
 = N^2+K\sum_u\Big(\sum_i d_{A_i}(u)\Big)^2\\
 &\le (1+K)N^2+K^2\sum_i E(A_i).
 \end{aligned}
\]
In the inner sum the $u=0$ term is $(\sum_i N_i)^2\le N^2$. For $u\ne0$ the second step counts only labels $(i,i)$ at each $u\ne0$. Counting all cells there would lose a power of $D$.
\end{proof}

\section{Closing the inductions}
In dimension zero $N\le B$ and the trivial estimate $E(A)\le N^3$ gives $E(A)\le B N^2$. For an irreducible curve, Lemma \ref{trans-int} shows that for $t\ne0$ the set $V\cap(V+t)$ has dimension zero and at most $B^2$ points. Each representation of $t$ is uniquely determined by its first point in this intersection, so $d_A(t)\le B^2$. Since $d_A(0)=N$ and $\sum_t d_A(t)=N^2$, we get
\[
 E(A)=N^2+\sum_{t\ne0}d_A(t)^2
 \le N^2+B^2\sum_{t\ne0}d_A(t)
 =N^2+B^2(N^2-N)\le(1+B^2)N^2.
\] At any dimension we can assign points to at most $B$ components and use $E(A)\le B^3\sum E(A_j)$ by subadditivity. We therefore prove the estimate for irreducible varieties of dimension $k\ge2$, assuming the lower-dimensional result for all degrees.

Set $\beta=a_k+\epsilon$. Choose $D\ge4B$ polynomially bounded in $B$ so that $C_0D^{-k}<1/2$ and
$8C_n^2B^{2n}C_0^{\beta-1}D^{-k\epsilon}\le1/2$.
The first requirement ensures that each nonempty cell has fewer than $N$ points. For the second it suffices to take
\[
 D\ge\big(16C_n^2 B^{2n} C_0^{\beta-1}\big)^{1/(k\epsilon)} .
\]
The maximum of this bound, $4B$ and $(3C_0)^{1/k}$, rounded up, is polynomially bounded in $B$ for fixed $n,k,\epsilon$. Fix this choice throughout the induction on $N$.

Assume $E(A_i)\le H N_i^\beta$ for smaller cardinalities. Summation and the cell bound give
\[
 \sum_i E(A_i)\le H(\max_i N_i)^{\beta-1}\sum_iN_i
 \le H C_0^{\beta-1}D^{-k(\beta-1)}N^\beta .
\]
For an empty cellular part the sum is zero. Multiplication by $8K^2$ introduces $D^{2(k-1)}$, so the net power is $2(k-1)-k(\beta-1)=-k\epsilon$. The cellular term is at most $HN^\beta/2$. The induction on dimension gives, when $W$ is nonempty,
\[
 E(W)\le C(BD)^{L'}|W|^{a_{k-1}+\epsilon}
 \le C(BD)^{L'}N^\beta .
\]
This uses $a_{k-1}\le a_k$, including equality for $k=2$. Since $\beta\ge2$, the diagonal term $8(1+K)N^2$ and $8E(W)$ together are bounded by a polynomial in $B$ times $N^\beta$. In particular, if all constants in the dimension-$k-1$ bound are dominated by $C'$ and its degree exponent by $L'$, the wall contribution plus the diagonal is at most
\[
 Q(B)N^\beta,\qquad Q(B)=8\left(1+C_n B^nD^{k-1}+C'(BD)^{L'}\right).
\]
For the empty wall use zero instead of the lower-dimensional bound. Choose $H=2Q(B)+1$, independent of $N$. The complete recurrence then reads
\[
 E(A)\le Q(B)N^\beta+\tfrac12 HN^\beta\le HN^\beta.
\]
For $N=1$ the energy equals $1\le H$. This proves the induction for every cardinality. Since $D\le cB^{u}$ for fixed $n,k,\epsilon$, each summand in $Q(B)$ is bounded by a fixed constant times a finite power of $B$. For reducible $V$, assign each point to one of the at most $B$ irreducible components; each component has degree at most $B$ and dimension at most $k$. Applying the preceding union estimate costs at most $B^3$ times the sum of component energies, and $\sum_j N_j^\beta\le (\sum_j N_j)^\beta=N^\beta$. Increasing the degree exponent by $3$ suffices. This completes the simultaneous induction on dimension and cardinality without any dependence on the defining coefficients.

\subsection*{Removing the power loss}

Finally let $k\ge3$, $a=a_k$ and $g=a-a_{k-1}>0$. The preceding estimate with $\epsilon=g/4$ gives
$E(W)\le C_B D^U N^{a-3g/4}$ for some $U$. Take $D=\lceil N^\delta\rceil$ with $\delta>0$ so small that $\delta U\le g/4$, $\delta(k-1)\le a-2$ and $k\delta<1/2$. For $N$ sufficiently large in terms of $n,k,B$, we have $D\ge4B$, the diagonal and wall now cost $O_B(N^a)$ and
\[
 \log(2+N_i)\le(1-k\delta/2)\log(2+N).
\]
Induct with target $HN^a\log^L(2+N)$. Write $L_N=\log(2+N)$ and $\xi=1-k\delta/2$. Since $D\ge N^\delta$, the size bound gives $2+N_i\le(2+C_0)N^{1-k\delta}$. The fixed factor is absorbed by $N^{k\delta/2}$ for large $N$, proving the logarithmic contraction above. In particular all nonempty cells are smaller than $A$. By induction,
\[
\begin{aligned}
8K^2\sum_i E(A_i)
 &\le 8K^2 H(\xi L_N)^L(\max_i N_i)^{a-1}\sum_i N_i\\
 &\le 8C_n^2B^{2n} C_0^{a-1}\xi^L
 D^{2(k-1)-k(a-1)}HN^aL_N^L.
\end{aligned}
\]
The exponent of $D$ is zero. Choose $L$ so the remaining coefficient is at most $1/2$. The other terms satisfy
\[
 (1+K)N^2\lesssim_B N^{2+\delta(k-1)}\le N^a,\qquad
 E(W)\lesssim_B N^{a-3g/4+\delta U}\le N^{a-g/2}.
\]
Thus the choice of $L$ precedes the choice of the induction constant. Let $N_0$ be so large that all preceding large-$N$ inequalities hold, and let $Q_B$ dominate $8(1+K)N^{2-a}+8E(W)N^{-a}$ for $N>N_0$. The two displayed power bounds prove that such a finite $Q_B$ exists. Take
\[
 H\ge\max\left\{2Q_B,\max_{1\le m\le N_0}\frac{m^{3-a}}{\log^L(2+m)}\right\}.
\]
Then the induction follows from
$E(A)\le\frac12 HN^a L_N^L+Q_B N^a\le HN^a L_N^L$ since $L_N>1$. For $N\le N_0$ the trivial bound applies by the chosen $H$. For a reducible variety, components with actual dimension below $k$ use the power estimate with $\epsilon=g/4$, so their energies are at most $C_B N_j^{a-3g/4}\le C_B N_j^aL_N^L$. The components of dimension $k$ use the just-proved logarithmic estimate. The union inequality and $\sum_j N_j^a\le N^a$ now complete the proof for all $V$.

For the sphere the complex dimension is $n-1$ and the degree is $2$. For the elliptic paraboloid $V=\{z_n=\sum_{i<n}z_i^2\}$, the first $n-1$ coordinates parameterize the variety, giving dimension $n-1$ and degree $2$. A real line $(x_0+t v, y_0+t w)$ in the graph would imply
\[
 y_0+tw=\|x_0\|^2+2t\langle x_0,v\rangle+t^2\|v\|^2
\]
for all real $t$. Comparison of the quadratic coefficients gives $v=0$ and then the linear coefficients give $w=0$. Thus no nonconstant line lies in the graph. For $n\ge4$ the logarithmic bound applies with $a=3-2/(n-1)$. When $k=2$ the wall exponent gap is zero; only the power-loss estimate is concluded here.\qed

\Needspace{5\baselineskip}
\section*{Code availability}
The associated Lean formalization project is available at
\href{https://github.com/alizeisnotalice/PTZ-Lean}{github.com/alizeisnotalice/PTZ-Lean}.
The mathematical proofs in this manuscript are presented independently of the extent of the corresponding formalization.

\section*{AI assistance and author responsibility}
The authors used OpenAI Codex for mathematical reasoning, proof development, literature searches, drafting, revision and \LaTeX{} typesetting. In particular, Codex assisted with the cell-pair argument and the induction on cardinality. OpenAI ChatGPT assisted with the present revision and typesetting. The authors take full responsibility for the content of this paper.

\end{document}